\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}

\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\mathrm{d}}
\title[Reciprocal moments at six CM parameters]{Reciprocal moments at six CM parameters\\and the last term of a truncated period}
\date{December 29, 2026}
\hypersetup{pdftitle={Reciprocal moments at six CM parameters and the last term of a truncated period},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We evaluate three reciprocal moments of six hypergeometric sums at split primes and three products at inert primes. The results give the formulas of Zhi-Hong Sun's Conjectures 5.40 and 5.42--5.46, interpreting the missing modulus in 5.42(iii) as the cube of the prime. For the full sum with squared denominator we retain a third digit, including a term depending on a Fermat quotient. A polynomial identity accounts for the contribution at the end of the summation. We derive the ordinary weighted formula from the logarithmic derivative of a modular equation and the classical series for the reciprocal of pi. The argument includes the level-three case where the modular form has a zero of order one third. At inert primes the two congruences of Chisholm, Deines, Long, Nebe and Swisher suffice away from thirteen explicitly evaluated pairs.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
In six conjectures of Zhi-Hong Sun \cite[pp.~2768--2773]{AIMS}, the same
binomial period occurs with the weights $1$, $1/(k+1)$, $1/(k+1)^2$
and $1/(2k-1)$. At a split prime the desired values are separate.
At an inert prime the question concerns a product. This change is essential:
the unweighted truncation is then divisible by $p^2$, and division by it
would lose the two digits on which a moment calculation depends.

For $d=3,4$ put
\[
 g_{3,k}=\binom{2k}k^2\binom{3k}k,\qquad
 g_{4,k}=\binom{2k}k^2\binom{4k}{2k},\qquad
 N_3=108,\quad N_4=256 .
\]
For each row of Table~\ref{data} let $p>3$ be a prime not dividing $z$.
Set $h_k=g_{d,k}z^{-k}$, and sum over $0\leq k<p$ in
\[
 S=\sum h_k,\quad K=\sum kh_k,\quad
 C=\sum\frac{h_k}{k+1},\quad C_2=\sum\frac{h_k}{(k+1)^2},\quad
 T=\sum\frac{h_k}{2k-1}.
\]
All congruences use rational numbers integral at $p$. An apparent
division by $p$ is performed before reduction. A minus superscript on a
sum deletes $k=p-1$. Let $D$ be the positive absolute value of the
order discriminant and let $L,H$ be the constant and slope of the
Ramanujan weight. We label a row $j$ by the last two digits of
Conjecture $5.j$ of \cite{AIMS}.

\begin{table}[ht]
\centering
\caption{Bases, discriminants and weights. The last column is used at inert primes.}\label{data}
\begin{tabular}{crrrrrr}
\toprule
$j$&$d$&$z$&$D$&$L$&$H$&$B$\\\midrule
40&3&$-48^3$&123&53&615&$2891/82$\\
42&4&$-288^2$&52&23&260&$568/39$\\
43&4&$-14112^2$&148&1123&21460&$1261240/111$\\
44&4&$1584^2$&88&19&280&$-719/3$\\
45&4&$396^4$&232&1103&26390&$-77862889/87$\\
46&4&$-6635520$&100&41&644&$1684/3$\\\bottomrule
\end{tabular}
\end{table}

Write $\leg{a}$ for the Legendre symbol. Split and inert refer to
$\leg{-D}=1$ and $-1$, respectively. When $p\mid D$ neither assertion
is made. At a split prime take $x,y$ from the appropriate column of
Table~\ref{forms}, writing $e$ for the number in parentheses and
$\eps$ for the column sign. In the last two columns $e$ is also the
degree of the Atkin--Lehner operator used below.
\begin{table}[ht]
\centering
\caption{Forms and column signs. The symbol in the second column equals $\eps$.}\label{forms}
\begin{tabular}{cccc}
\toprule
$j$&$\eps$&$+1$&$-1$\\ \midrule
40&$(p/3)$&$4p=x^2+123y^2\ (1)$&$4p=3x^2+41y^2\ (3)$\\
42,43,46&$(-1/p)$ for 42,43&$p=x^2+my^2\ (1)$&$2p=x^2+my^2\ (2)$\\
&$(p/5)$ for 46&\multicolumn{2}{c}{$m=D/4=13,37,25$, respectively}\\
44,45&$(2/p),(-2/p)$&$p=x^2+2my^2\ (1)$&$p=2x^2+my^2\ (2)$\\
&&\multicolumn{2}{c}{$m=D/8=11,29$, respectively}\\ \bottomrule
\end{tabular}
\end{table}
Hereafter use the abbreviations
\begin{equation}\label{defs}
 \lambda=N_d/z,\qquad \sigma=(d-1)/d^2,\qquad r=L/H,\qquad
 B=1+\frac{\lambda-1}{\lambda\sigma}r^2.
\end{equation}
For split primes put $Y=y^2/e$, $W=DY$. In particular, $4p-W$ is
$x^2$ or $3x^2$ in row 40, $4x^2$ in each other first column,
and $2x^2$ or $8x^2$ in the other second columns. We shall check the
domains and the factors $e$ in Section~\ref{sec:forms}.

\subsection{Main results}
The first result captures the change of sign in the second genus.
The proof is in Section~\ref{sec:weighted}.
\begin{introtheorem}[Two moments at split primes]\label{A}
For every row of Tables~\ref{data} and \ref{forms}, if $p>3$,
$p\nmid z$ and $\leg{-D}=1$, then
\begin{equation}\label{SK}
 S\equiv\eps(-W+2p+p^2/W),\qquad
 K\equiv r(\eps p-S)\pmod{p^3}.
\end{equation}
\end{introtheorem}

The remaining coefficients depend on the row alone. Define
\begin{align}
 b&=(4/\lambda-4)r,&c&=2(\lambda-1)r,&A&=-DB,\notag\\
 U&=\frac{D(2-b)+(4\sigma+2)A}{2\sigma},&
 V&=4+\frac{b}{2\sigma},&
 u&=2\sigma\lambda A+D(1+c),\notag\\
 v&=4\sigma\lambda-c-2,& w&=-(1+c)/D.\label{coeffs}
\end{align}
\begin{introtheorem}[Full reciprocal sums]\label{B}
Under the hypotheses and with the notation of Theorem~\ref{A},
all three congruences hold modulo $p^3$:
\begin{align}
 C&\equiv\eps(AY+2p)-p^2,\label{C}\\
 T&\equiv\eps(uY+vp+wp^2/Y),\label{T}\\
 C_2&\equiv\eps\left(UY+Vp+\frac{(b-2)p^2}{2\sigma W}\right)
      -(2+1/\sigma)p^2-pz^{1-p}.\label{C2}
\end{align}
\end{introtheorem}
In \eqref{C2} the last term is $-p+p^2q_p(z)$ modulo $p^3$,
where $q_p(z)=(z^{p-1}-1)/p$.
Reducing modulo $p^2$ gives the requested $\eps(UY+Vp)-p$.
Section~\ref{sec:rec} proves the formulas including the extra digit.

\begin{introtheorem}[Inert products]\label{Cth}
In every row of Table~\ref{data}, for each prime $p>3$ with
$p\nmid z$ and $\leg{-D}=-1$,
\[
 SC\equiv Bp^2\pmod{p^3}.
\]
\end{introtheorem}
Section~\ref{sec:inert} supplies the proof. The modulus in row 42 is our
explicit interpretation of the missing modulus in \cite[Conjecture 5.42(iii)]{AIMS}.
The other rows have this precision in print.
The same calculation determines two further products without
assuming that the first multiple of $p^2$ in $S$ is nonzero.

\begin{introcorollary}[Two further products]\label{Dth}
For the rows and primes of Theorem~\ref{Cth},
\[
 ST\equiv 2\sigma\lambda Bp^2,\qquad
 SC_2\equiv(2+1/\sigma)Bp^2\pmod{p^3}.
\]
\end{introcorollary}
We prove Corollary~\ref{Dth} at the end of Section~\ref{sec:inert}.

\subsection{Previous results and scope}
Sun \cite[Remarks 5.8 and 5.9]{AIMS} records earlier results modulo $p$
and conjectures of Zhi-Wei Sun modulo $p^2$. For rows 42--46 the
unweighted split values are due to Sun and Ye
\cite[Theorems 1.10--1.12 in v4]{SY}. Sun's more recent preprint
\cite[Theorems 6.7--6.11]{SunII} gives the corresponding
Ramanujan weights and $C^-$, and Remark 6.1 there describes further
deductions for the shortened sums. We give a common derivation
including row 40. We use the sign of \cite[Theorem 6.8, v2]{SunII}.
The product identity is Sun's \cite[Theorem 2.1]{SunII}.
We include a differential proof, also used in our earlier preprint
\cite[Section 3, Proposition 3.1]{periods}, to keep track of the extra terms. Thus the scope here
includes several earlier evaluations and their consequences.
For rows 43--46 Sun \cite[Theorem, (1)]{SunW} also gives the linear
combination $HK+LS$ modulo $p^3$ at both split and inert primes.
For a related prefix formula on quartic CM fibres, subject to its
local hypotheses at $p>7$, see \cite[Corollary 3.4]{prefix}.
The reciprocal moments require the additional identities below.

Our ordinary argument uses the modular equation of Beukers
\cite{Bkr} together with the series in Chan and Cooper \cite{CC}.
The slope comes directly from the real period identity. The inert
argument uses the congruences of Chisholm, Deines, Long, Nebe and
Swisher \cite{CD}. We give explicit checks at the primes where their
unit hypotheses preclude a direct application.
\section{Proof strategy and dependencies}
The finite calculation is common to both branches. For the ordinary
branch one also needs the slope of the modular equation. At inert
primes a weighted evaluation to one digit less suffices, since we
square a multiple of $p$. The diagram separates these two uses.
\begin{center}
\begin{tikzpicture}[>=Stealth,box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,font=\small},
ext/.style={box,dashed,draw=citeblue},res/.style={box,thick,fill=black!7}]
\node[ext] (b) at (0,0) {Beukers \cite{Bkr}\\modular equation};
\node[ext] (c) at (4.6,0) {Chan--Cooper \cite{CC}\\CM values and slopes};
\node[ext] (s) at (9.2,0) {CM congruences\\\cite[Thms.~1--2]{CD}};
\node[box] (p) at (0,-1.7) {Lemma \ref{polynomial}\\polynomial lift};
\node[box] (q) at (4.6,-1.7) {Lemma \ref{slope}\\real derivative};
\node[box] (e) at (9.2,-1.7) {Lemma \ref{curves}\\CM models};
\node[box] (g) at (0,-3.4) {Lemma \ref{genus}\\forms};
\node[res] (a) at (4.6,-3.4) {Theorem \ref{A}\\ordinary moments};
\node[box] (k) at (9.2,-3.4) {Section \ref{sec:inert}\\unit and finite cases};
\node[box] (f) at (0,-5.1) {Lemma \ref{finite}\\finite identities};
\node[res] (t) at (4.6,-5.1) {Theorem \ref{B}\\reciprocal moments};
\node[res] (i) at (9.2,-5.1) {Theorem \ref{Cth}\\product};
\foreach \x/\y in {b/p,c/q,c/e,s/e,p/a,q/a,g/a,a/t,e/k,k/i,f/t}
 \draw[->] (\x)--(\y);
\draw[->] (f.south)--++(0,-.45)-|(i.south);
\end{tikzpicture}
\end{center}
Dashed boxes are external inputs. The other light boxes denote internal
arguments and the shaded ones the three principal conclusions.
Theorem~\ref{Cth}, its finite checks and Lemma~\ref{finite} also give
Corollary~\ref{Dth}.
The modular parametrization from \cite[Appendix C]{Bkr} is used throughout
Sections~\ref{sec:mod} and \ref{sec:inert}. The model check also uses
Deuring's reduction theorem.

\section{Finite identities with both endpoints}\label{sec:finite}
The recurrence is a convenient way to work with the last term without
inverting a multiple of $p$ modulo $p^3$.
\begin{lemma}\label{finite}
For $d=3,4$, any prime $p>3$ and any $p$-adic unit $z$, the sums above
are integral at $p$ and
\begin{align}
 SC^-&\equiv S^2+\frac{\lambda-1}{\sigma\lambda}K^2+p^2\pmod{p^3},
 &C&\equiv C^--p^2\pmod{p^3},\label{prod}\\
 T&=2\sigma\lambda C+2(\lambda-1)K-S-\frac{4p^2}{2p-1}h_p,\label{telT}\\
 C_2&=\frac{2(1-1/\lambda)}{\sigma}K-\frac S\sigma
     +(2+1/\sigma)C-\frac{2p}{\sigma\lambda}h_p.\label{telC}
\end{align}
In addition, $h_p\equiv(\sigma\lambda/2) z^{1-p}\pmod{p^2}$.
\end{lemma}
\begin{proof}
Writing $a_k=g_{d,k}/N_d^k$, taking successive factorial ratios gives
\begin{equation}\label{ratio}
 (k+1)^3h_{k+1}=\lambda(k+1/2)(k^2+k+\sigma)h_k,\qquad h_0=1.
\end{equation}
Thus $h_k=a_k\lambda^k$ with
$a_k=(1/2)_k(1/d)_k(1-1/d)_k/(k!)^3$, using rising factorials.
The exceptional denominator in $T$ cancels against $(1/2)_k$ at
$k=(p+1)/2$. To evaluate the other endpoint, for $1\le j\le4$
write
\[
 \binom{jp}p=j\prod_{i=1}^{p-1}\left(1+\frac{(j-1)p}{i}\right)
 \equiv j \pmod {p^2}.
\]
Indeed $\sum_{i=1}^{p-1}1/i\equiv0\bmod p$ by pairing $i$ with $p-i$.
For $\binom{4p}{2p}$ use $\binom{4p}p\binom{3p}p/\binom{2p}p$.
Consequently $g_{d,p}\equiv g_{d,1}=N_d\sigma/2\bmod p^2$, giving the
asserted value of $h_p$. At $k=p-1$ the right multiplier in
\eqref{ratio} is $-\lambda\sigma/2\bmod p$, a unit. It follows that
$h_{p-1}\equiv-p^3\bmod p^4$. This proves integrality and the correction
in \eqref{prod}.

For the product, regard $\lambda$ temporarily as a variable. Set
$\theta=\lambda\,\dd/\dd\lambda$, $M=\theta K$, so $\theta S=K$.
Sum \eqref{ratio} before and after dividing by $k+1$. The polynomial
part of $(k+1/2)(k^2+k+\sigma)/(k+1)$ is $k^2+k/2+\sigma$ and the
remainder term is $-\sigma/(2(k+1))$. Hence
\begin{align*}
 p^3h_p&=(\lambda-1)\theta M+\lambda(3M/2+(\sigma+1/2)K+\sigma S/2),\\
 p^2h_p&=(\lambda-1)M+\lambda(K/2+\sigma S-\sigma C/2).
\end{align*}
The expression
\[
 E=(1-1/\lambda)(2SM-K^2)+SK+\sigma S^2
\]
has no pole at zero. Since $\theta(2SM-K^2)=2S\theta M$, the first
identity gives
\begin{align*}
 (\theta+1)E
 &=3SM+2(1-1/\lambda)S\theta M+(1+2\sigma)SK+\sigma S^2\\
 &=2p^3 a_p\lambda^{p-1} S.
\end{align*}
Divide the coefficient of degree $j$ by $j+1$ over the rationals, then
evaluate at our unit. Only $k=0$ below has a denominator divisible by $p$:
\[
 E=2p^3a_p\sum_{k=0}^{p-1}\frac{a_k\lambda^{p-1+k}}{p+k}
 \equiv 2p^2a_p\lambda^{p-1}\equiv\sigma p^2\pmod{p^3}.
\]
Rearranging the second identity gives
\[
 SC-S^2-\frac{1-1/\lambda}{\sigma}K^2
 =\frac E\sigma-\frac{2p^2h_p}{\sigma\lambda}S.
\]
As $2h_p/(\sigma\lambda)\equiv1\bmod p$, replacing $C$ by $C^-$
cancels the last term. This proves \eqref{prod}.

For \eqref{telT}, put $G_k=4k^2h_k/(2k-1)$. Then
\[
 G_{k+1}=2\lambda(k+\sigma/(k+1))h_k,\qquad
 G_k=(2k+1+1/(2k-1))h_k.
\]
Summing $G_{k+1}-G_k$ gives $G_p$ since $G_0=0$.
Finally
\[
 \frac{(k+1/2)(k^2+k+\sigma)}{(k+1)^2}
 =k-\frac12+\frac{\sigma+1/2}{k+1}-\frac{\sigma}{2(k+1)^2}.
\]
The left side of \eqref{ratio} after this division sums to $K+ph_p$.
Solving for $C_2$ gives \eqref{telC}.
\end{proof}
\section{Quadratic forms and integral parameters}\label{sec:forms}
We first match the two forms at each discriminant with the two signs.
\begin{lemma}\label{genus}
For every admissible split prime, the column of Table~\ref{forms}
specified by $\eps$ exists. Both $W$ and $4p-W$ are units, and
$p\nmid H$.
\end{lemma}
\begin{proof}
A split odd prime prime to $D$ is represented by a primitive positive
form of discriminant $-D$. In fact choose $b_0^2\equiv-D\bmod 4p$ by
combining the square root modulo $p$ with the parity prescribed by $D$,
and use $[p,b_0,(b_0^2+D)/(4p)]$. Here $[a,b_0,c_0]$ represents
$au^2+b_0uv+c_0v^2$. Reduce it by translating the first variable to put
$|b_0|\le a$ and interchanging the variables if $c_0<a$. Each interchange
strictly decreases the leading coefficient. Allowing either sign change
on the boundary, the list follows by taking $1\le a\le\sqrt{D/3}$,
$|b_0|\le a$, $c_0=(D+b_0^2)/(4a)\in\mathbb Z$, $a\le c_0$,
$\gcd(a,b_0,c_0)=1$, with $b_0\ge0$ if $|b_0|=a$ or $a=c_0$:
\[
\begin{array}{c|cc}
 D&\text{first}&\text{second}\\\hline
123 &[1,1,31]&[3,3,11]\\
4m,\ m=13,37,25 &[1,0,m]&[2,2,(m+1)/2]\\
8m,\ m=11,29 &[1,0,2m]&[2,0,m].
\end{array}
\]
For $123$, completing the square after multiplication by $4$ gives the
two displays in the table, with $x=2u+v$, $y=v$.
Reduction modulo $3$ distinguishes the forms, and modulo $41$ it gives
the matching sign since $(3/41)=-1$. For $D=4m$ multiply the second
form by $2$ to get $(2u+v)^2+mv^2$. An odd prime in the first form
is $1\bmod4$ and one in the second is $3\bmod4$ when $m=13,37$:
in the second case both squares are odd and $1+m\equiv6\bmod8$.
When $m=25$ the distinction is modulo $5$, since $2$ is a nonsquare.
Combining with $p\equiv1\bmod4$ gives $1,9$ versus $13,17\bmod20$.
For $D=8m$ the two forms have $(p/m)=1,-1$ because $(2/m)=-1$ for
$m=11,29$. Quadratic reciprocity and $\leg{-2m}=1$ give the signs
in Table~\ref{forms}. In all cases $p\mid y$ or $p\mid x$ forces both
by reduction modulo $p$, contradicting the valuation one of the norm.
This proves the unit assertions about $W$ and $4p-W$.

The only primes $p>3$ dividing $H$ but not $Dz$ in rows
$40,42,43,44,45,46$ are respectively
\[
 \{5\},\quad\{5\},\quad\{5,29\},\quad
 \{5,7\},\quad\{5,7,13\},\quad\{7,23\}.
\]
They are all inert, as is seen by reducing $-D$ modulo each prime
and raising to the power $(p-1)/2$.
\end{proof}

\section{The modular equation and its derivative}\label{sec:mod}
Let $N=3$ for $d=3$ and $N=2$ for $d=4$.
Write $a=27,64$, respectively, so $4a=N_d$. With
$q=\exp(2\pi i\tau)$ in the upper half-plane, put
\[
 \eta(\tau)=q^{1/24}\prod_{j\ge1}(1-q^j),\quad
 h=\left(\frac{\eta(N\tau)}{\eta(\tau)}\right)^{24/(N-1)},\quad
 t=\frac{h}{(1+ah)^2},\qquad \Theta=q\frac{\dd}{\dd q}\log h.
\]
The $h$ without an index is a modular function. Set
$F(t)=\sum_{k\ge0}g_{d,k}t^k$ and $F_p(t)=\sum_{0\le k<p}g_{d,k}t^k$.
We use the parametrizations in \cite[Appendix C, Sections 9.2--9.3]{Bkr}:
$t$ is a Hauptmodul for the Fricke extension of $\Gamma_0(N)$,
$\Theta=F(t)$ at infinity and
\[
 t\Theta^d=(\eta(\tau)\eta(N\tau))^{24/(N+1)} .
\]
Indeed $\Theta=(NE_2(N\tau)-E_2(\tau))/(N-1)$, where
$E_2(\tau)=1-24\sum_{n\ge1}nq^n/(1-q^n)$.
The eta transformation at $-1/(N\tau)$ gives
$h\mapsto 1/(a^2h)$ and $\Theta\mapsto-N\tau^2\Theta$.
Thus the weight-two character is trivial on $\Gamma_0(N)$ and negative
on its Fricke coset. The product on the right is nonzero in the upper
half-plane. At the unique pole of $t$ the normalized zero order of
$\Theta$ is $1/d$. At the cusp, $t=q+O(q^2)$ and $\Theta=1+O(q)$
have integral expansions by their products. These are the hypotheses
of Beukers' Assumption (II), except for the strict order bound at $d=3$.

\begin{lemma}[A derivative at the boundary order]\label{polynomial}
Let $P(X,t)$ be Beukers' polynomial \cite[(6), Proposition 5.1]{Bkr}
for these forms. If $p>3$, $t_0\in\Zp$, and $X(t)$ is a local branch
with $P(X(t),t)=0$ and $X(t_0)=v_0$ an algebraic $p$-adic unit, then
\[
 v_0\equiv F_p(t_0),\qquad X'(t_0)\equiv F_p'(t_0)\pmod{p^3}.
\]
The derivative here is with respect to $t$.
\end{lemma}
\begin{proof}
The polynomial used, as a function of $\tau$, is
\[
 \left(1-\frac{\Theta(p\tau)}{\Theta(\tau)}X\right)
 \prod_{k=0}^{p-1}\left(p^2-\frac{\Theta((\tau+k)/p)}{\Theta(\tau)}X\right).
\]
Its coefficients are polynomials in $t$ by the modularity argument of
\cite[Section 5]{Bkr}. Parts (i)--(iii) of Proposition 5.1, also used
in the proof of Theorem 6.1 there at order $1/3$, give
$P\equiv X^p(A_0(t)+B_0(t)X)\bmod p^3$, $B_0\equiv1\bmod p$.
To see the divisibility behind the middle assertion, terms of degree
$\le p-2$ use at least two constants $p^2$ from the product.
For degree $p-1$ the terms with one such constant contain the sum
of the reciprocals of the $p$ ratios. This is divisible by $p$ in the
$q$-expansion because summing $1/\Theta((\tau+k)/p)$ over $k$ filters
the integral series by multiples of $p$. The full product of the ratios
reduces to $\Theta(\tau)/\Theta(\tau)^p$ modulo the prime over $p$
in the cyclotomic coefficient ring, by setting the $p$th roots of
unity to one. Multiplication by $\Theta(p\tau)/\Theta(\tau)$ gives
one modulo that prime. The symmetric coefficients are rational and
integral in the $q$-expansion by Galois invariance, so this last
reduction is modulo $p$. Integral inversion of $t=q+O(q^2)$ carries
these divisibilities to the polynomial coefficients.

The formal root $R=\Theta(\tau)/\Theta(p\tau)$ has constant term one.
Hence $A_0+B_0R\equiv0$. Theorem 1.13 of \cite{Bkr} gives
$R\equiv F_p\bmod p^3$ for $d=4$. For $d=3$ the potential correction
from \cite[Theorem 6.1 and Corollary 6.2]{Bkr} is
$(g_{3,p}-g_{3,1})t^p$. In fact the degree bound after inverting
$B_0=1+pB_1$ modulo $p^3$ is
$\lfloor p/3\rfloor+2\lfloor(p+1)/3\rfloor\le p$.
The coefficient at $t^p$ is the stated difference because
$t(p\tau)=t^p+O(t^{p+1})$. In the product for $\binom{jp}p$ used in
Lemma~\ref{finite}, the sum of reciprocal squares vanishes modulo $p$
by summing a nontrivial power over $\Fp^\times$. Pairing $i,p-i$
then gives $\sum 1/i\equiv0\bmod p^2$, and
$2\sum_{i<l}1/(il)=(\sum 1/i)^2-\sum 1/i^2$ vanishes modulo $p$.
Thus $\binom{jp}p\equiv j\bmod p^3$ for $j=2,3$, which proves
$g_{3,p}\equiv12\bmod p^3$ for the actual coefficient
$\binom{2p}p^2\binom{3p}p$.

We have proved the polynomial congruence $A_0+B_0F_p\equiv0$.
Evaluate at $t_0$ and subtract the identity obtained from $P(v_0,t_0)$
after division by $v_0^p$. Since $B_0(t_0)$ is a unit, this proves the
value congruence. At that point
\[
 P_X\equiv v_0^pB_0,\qquad
 P_t\equiv v_0^p(A_0'+B_0'v_0)\equiv-v_0^pB_0F_p'\pmod{p^3}.
\]
The omitted term in $P_X$ is a multiple of $A_0+B_0v_0$.
Implicit differentiation gives the derivative assertion. Only
polynomials have been evaluated at a possible $p$-adic boundary point.
\end{proof}

For each row choose the CM argument
\[
 \alpha=\begin{cases}
 (3+\sqrt{-123})/6&j=40,\\
 (1+\sqrt{-m})/2&j=42,43,46,\quad m=D/4,\\
 \sqrt{-m/2}&j=44,45,\quad m=D/8.
 \end{cases}
\]
All square roots with negative argument have positive imaginary part.
\begin{lemma}[Slope from a real period]\label{slope}
For these arguments, $t_0=t(\alpha)=1/z$ and, with primes now denoting
$\tau$-derivatives,
\[
 \delta=\frac{t(\alpha)}{t'(\alpha)}
 \left(\frac{2}{\alpha-\bar\alpha}+
                 \frac{\Theta'(\alpha)}{\Theta(\alpha)}\right)=-r.
\]
\end{lemma}
\begin{proof}
Use Chan--Cooper \cite[Theorem 2.1, (10), (13), Tables 1, 4 and 5]{CC}.
In their notation the triples are $(27,6,0)$ and $(64,12,0)$,
$w=h/(1+ah)$ and $x=w(1-aw)=t$. Their recurrence (7) with last
parameter zero gives $\binom{2k}k s(k)=g_{d,k}$ by taking successive
ratios. The levels and their indices are $(3,41)$ for row 40,
$(2,m)$ for the other five. The negative choices of $q$ apply in
rows 40, 42, 43, 46, and the positive choices in 44, 45.
In either case their $\rho=2\pi\operatorname{Im}\alpha$. The cited
tables give $t_0$ and the ratio $r$ of \eqref{defs} as the additive constant in
the weight $k+r$. Thus
\[
 \sqrt{1-4at_0}\,(t_0 F'(t_0)+rF(t_0))=1/\rho ,
\]
where $F'$ denotes the derivative of the power series.

For clarity, at all these points $|q|<10^{-4}$. The product for $h$
gives $|h|\le |q|\exp(24|q|/(1-|q|)^2)$ by bounding each geometric
factor by $(1-|q|^j)^{-1}$. Thus $|ah|<1/100$ and
$|4at|<1$ throughout this disc. This justifies the series
parametrization there. The quotient $\mu=(1-ah)/(1+ah)$ is
positive at the real $q$ in question and $\mu^2=1-4at$.
The eta identity above implies $\Theta(\alpha)\ne0$, and
$t'/t=2\pi i\mu\Theta$ implies $t'(\alpha)\ne0$. It follows that
\[
 \delta=\frac{t_0 F'(t_0)}{F(t_0)}
        -\frac{1}{\rho\mu F(t_0)}=-r.
\]
\end{proof}

\section{The ordinary value and weight}\label{sec:weighted}
We give the change of variables in the proof of
\cite[Theorems 1.16 and 1.22]{Bkr} explicitly, so that the boundary
case uses Lemma~\ref{polynomial} in place of an extra order hypothesis.
\begin{proof}[Proof of Theorem~\ref{A}]
Write $\xi=c_0\alpha+d_0$, where the following choices give
$\xi\bar\xi=ep$:
\[
\begin{array}{c|ccc}
 j& c_0& d_0\ (e=1)&d_0\ (e>1)\\\hline
40&3y&(x-3y)/2&3(x-y)/2\\
42,43,46&2y&x-y&x-y\\
44,45&2y&x&2x
\end{array}
\]
Indeed $\xi$ is $(ex+y\sqrt{-123})/2$ in row 40,
$x+y\sqrt{-m}$ in rows 42,43,46 and $ex+y\sqrt{-2m}$ in rows
44,45. In row 40 the norm forces equal parity of $x,y$, and for
$2p=x^2+my^2$ both are odd. Thus $N\mid c_0$ and $e\mid d_0$.
Choose the sign of $y$ so that $\xi$ is a $p$-adic unit at the fixed
split embedding, possible since the two conjugates have integral
valuations summing to one.

Put $u=-c_0$, $w=d_0+c_0(\alpha+\bar\alpha)$. Then $e\mid w$ and
$\gcd(u/e,w)=1$. Indeed, a common prime would divide
$p=(u/e)u|\alpha|^2+(d_0/e)w$, since $N\lvert\alpha\rvert^2$ is integral.
If that prime were $p$, then $p\mid c_0,d_0$, contradicting the norm.
Choose $a_0,b_0$ with $a_0w-b_0u=e$ and $e\mid a_0$ by Bezout.
The matrix with rows $(a_0,b_0),(u,w)$ lies in $\Gamma_0(N)$
for $e=1$. For $e=N$ its product on the right with the inverse of
$\left(\begin{smallmatrix}0&-1\\N&0\end{smallmatrix}\right)$
is integral of determinant one with lower left entry $-w$.
Consequently its weight-two character is $\eps$.

Multiplying $a_0\alpha+b_0$ by $\xi$ and using
$\alpha^2=(\alpha+\bar\alpha)\alpha-|\alpha|^2$ shows that
\[
 \frac{a_0\alpha+b_0}{u\alpha+w}=\frac{\alpha+k}{p},\qquad
 k=\frac{-a_0 c_0|\alpha|^2+b_0 d_0}{e}\in\mathbb Z.
\]
Here $u\alpha+w=\bar\xi$. With this integer $k$, the branch
$X=p^2\Theta(\tau)/\Theta((\tau+k)/p)$ in Lemma~\ref{polynomial}
satisfies
\[
 v_0=X(t_0)=\frac{e p^2}{\eps\bar\xi^2}
            =\eps\xi^2/e
\]
by modularity. The function is unchanged by replacing $k$ by $k+p$.
Writing $J=\Theta'/\Theta$, differentiation of the transformation
law $\Theta(\gamma\tau)=\eps(u\tau+w)^2\Theta(\tau)/e$
and $\gamma'\!(\tau)=e/(u\tau+w)^2$ gives
\[
 eJ((\alpha+k)/p)=2u\bar\xi+\bar\xi^2 J(\alpha).
\]
Therefore
\begin{align*}
 t_0 X'(t_0)&=v_0\frac{t_0}{t'(\alpha)}
  \left((1-\bar\xi/\xi)J(\alpha)+2c_0/\xi\right)\\
 &=v_0\frac{\xi-\bar\xi}{\xi}\,\delta
   =(v_0-\eps p)\delta.
\end{align*}
Here $X'$ denotes the derivative in $t$. The two lemmas now give
$S\equiv v_0$ and $K\equiv r(\eps p-S)$ because $H$ is a unit.
Finally, $s=\xi+\bar\xi$ satisfies $s^2/e=4p-W$ by the three formulas
for $\xi$. As $\xi\equiv s\bmod p$,
\[
 \xi^2/e=s^2/e-2p-ep^2/\xi^2
 \equiv 4p-W-2p-p^2/(4p-W)\equiv -W+2p+p^2/W\pmod{p^3}.
\]
This proves Theorem~\ref{A}.
\end{proof}
\section{Reciprocal sums at split primes}\label{sec:rec}
We now carry the calculation through one more digit for the squared
denominator. In particular the correction depends on $z$ itself.
\begin{proof}[Proof of Theorem~\ref{B}]
By Lemma~\ref{genus} and \eqref{SK}, $S$ is a unit. Use
\eqref{prod} with $K=r(\eps p-S)$ modulo $p^3$ to find
\[
 SC^-\equiv S^2+(B-1)(\eps p-S)^2+p^2,\qquad
 C^-\equiv BS-2\eps(B-1)p+Bp^2/S.
\]
As $1/S\equiv-\eps/W\bmod p$, the two terms containing $p^2/W$
cancel. We obtain $C^-\equiv\eps(-BW+2p)$. This gives \eqref{C}.
In \eqref{telT}, the last term is $+2\sigma\lambda p^2\bmod p^3$,
which cancels the correction $-2\sigma\lambda p^2$ from $C$. Hence
\begin{align*}
 T&\equiv2\sigma\lambda C^-+c\eps p-(1+c)S\\
 &\equiv\eps\left((2\sigma\lambda A+D(1+c))Y
    +(4\sigma\lambda-c-2)p-\frac{(1+c)p^2}{DY}\right).
\end{align*}
This is \eqref{T}. Finally, \eqref{telC} becomes
\[
 C_2\equiv \frac{b-2}{2\sigma}S-\frac{b}{2\sigma}\eps p
              +(2+1/\sigma)C-pz^{1-p}\pmod{p^3}.
\]
The coefficient of $\eps p$ after substitution is
$[2(b-2)-b]/(2\sigma)+4+2/\sigma=4+b/(2\sigma)$.
The $Y$ and $p^2/W$ terms are respectively
$\eps[(2-b)D/(2\sigma)+(2+1/\sigma)A]Y$ and
$\eps(b-2)p^2/(2\sigma W)$. The two remaining endpoint terms are
$-(2+1/\sigma)p^2-pz^{1-p}$, proving \eqref{C2} and Theorem~\ref{B}.
\end{proof}

Here are the substitutions needed to identify each formula with its
numbered version. The following tables use \eqref{defs} and \eqref{coeffs}.
For instance row 40 has $\lambda=-1/1024$,
$B=1+(1025)(9/2)(53/615)^2=2891/82$, giving $A=-123B=-8673/2$.
\[
\begin{array}{r|rrr}
 j&A&U&V\\\hline
40&-8673/2&280605/4&-791\\
42&-2272/3&96032/9&-908/3\\
43&-5044960/3&467407904/9&-1302668/3\\
44&63272/3&-4221712/9&21292/3\\
45&622903112/3&-75716418640/9&128477452/3\\
46&-168400/3&12142400/9&-52796/3
\end{array}
\]
\[
\begin{array}{r|rrr}
 j&u&v&w\\\hline
40&19903/192&-8425/4608&-31/4608\\
42&2357/54&-2365/1296&-41/2592\\
43&2469371/18522&-5897725/3111696&-37649/6223392\\
44&22829/297&-73085/39204&-8471/862488\\
45&69026153/323433&-736357445/384238404&-3035509/768476808\\
46&19025/216&-194161/103680&-45239/5184000
\end{array}
\]
For the second column of signs in Table~\ref{forms} the respective
coefficients of $y^2,p,p^2/y^2$ in $T$ are $-u/e,-v,-ew$.
The two coefficients of $p$ in $C_2$ at precision $p^2$ are
$V-1,-V-1$. For example in row 43 they are $-1302671/3,1302665/3$.
This accounts for the non-opposite coefficients in the two genera.
Another sign check is $p=19$ in row 43. The representation $2p=1+37$
gives $S\equiv3646$ and $K\equiv6509\bmod6859$.
Consequently $21460K+1123S\equiv6099\equiv-1123p$, whereas the
positive choice gives $760$. This is consistent with the revised
formula of \cite[Theorem 6.8]{SunII}. At $p=1123$ the proof uses
$H=21460$ as a unit and never divides by $L$.

\section{The inert products}\label{sec:inert}
The classical period determines the ratio of coefficients in the
Ramanujan weight. To apply the supersingular congruences we also
identify the field of complex multiplication and verify good reduction.

\begin{lemma}\label{curves}
For $\lambda$ in Table~\ref{data}, let $\nu(1-\nu)=\lambda/4$.
The two choices of $\nu$ in the appropriate model
\[
 E_3:\quad y^2+xy+(\nu/27)y=x^3,\qquad
 E_4:\quad y^2=x(x^2+x+\nu/4)
\]
give complex multiplication by an order of $\mathbb Q(\sqrt{-D})$.
At every prime $p>3$ prime to $z$ these models have good reduction.
\end{lemma}
\begin{proof}
The discriminants are $\nu^3(1-\nu)/27^3$ and $\nu^2(1-\nu)$.
The roots of $X^2-X+\lambda/4$ are integral at every place over $p$
and have unit product. This proves the reduction assertion. Directly
from the Weierstrass invariants,
\[
 j_3=\frac{27(9-8\nu)^3}{\nu^3(1-\nu)},\qquad
 j_4=\frac{64(4-3\nu)^3}{\nu^2(1-\nu)}.
\]
Since $\lambda=4at_0$, we may take $\nu=ah/(1+ah)$ at $\alpha$.
Substitution gives
\[
  j_3=(1+3h)^3(1+27h)/h^3,\qquad
  j_4=(1+16h)^3/h^2.
\]
These are $j(N\tau)$ at $\tau=\alpha$. We detail the identification.
The expressions as functions of $\tau$ are modular for $\Gamma_0(N)$
and can have poles only at its two cusps, since $h$ is an eta
quotient without zeros in the upper half-plane. At infinity
\[
 h=\begin{cases}
 q(1+12q+90q^2+508q^3+O(q^4)),&N=3,\\
 q(1+24q+300q^2+O(q^3)),&N=2 .
 \end{cases}
\]
Expansion gives $q^{-N}+744+O(q)$ in each case. After the Fricke
substitution $h\mapsto1/(a^2 h)$ the two expressions become
$(1+27h)(1+243h)^3/h$ and $(1+256h)^3/h$, with principal part
$q^{-1}$, agreeing with $j(-1/\tau)=j(\tau)$. Subtraction of
$j(N\tau)$ therefore gives a holomorphic function on the compact curve
vanishing at infinity. The Fricke substitution also replaces $\nu$
by $1-\nu$. Thus the two invariants are $j(N\alpha)$ and $j(\alpha)$.
The lattices of these two quadratic arguments have rational
endomorphism field $\mathbb Q(\alpha)=\mathbb Q(\sqrt{-D})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cth}]
First take $p\nmid (z-N_d)HL$. By Lemma~\ref{curves} and Deuring's
criterion, in the form \cite[Theorem 1.1]{Deuring}, the relevant
curve has supersingular reduction. The classical parameter
$\lambda$ is rational, $0<|\lambda|<1$, and the weight is
$1+(H/L)k$ by Lemma~\ref{slope} and the series used there.
Both parameters are $p$-adic units. Since $p$ is odd and $1-\lambda$
is a unit, $\mathbb Q(\sqrt{1-\lambda})$ is unramified at $p$.
The curves are exactly the models in \cite[Section 2]{CD} with
$\nu=(1\pm\sqrt{1-\lambda})/2$. Theorems 1 and 2 there give
\[
 S+(H/L)K\equiv-\leg{1-\lambda}p,\qquad S\equiv0\pmod{p^2}.
\]
Thus $K^2\equiv r^2p^2\bmod p^3$. The difference $S(C-C^-)$ is
divisible by $p^4$. Substitution in \eqref{prod} gives
$SC\equiv(1+(\lambda-1)r^2/(\sigma\lambda))p^2$ as claimed.

For completeness the next table handles every admissible inert prime
excluded above. The middle column lists the distinct prime divisors
of $(z-N_d)HL$ after removing those dividing $6zD$. The last column
gives $(p,SC\bmod p^3)$ after retaining only inert primes.
\[
\begin{array}{c|l|l}
j&\text{possible primes}&\text{inert certificates}\\\hline
40&5,53&(5,75)\\
42&5,23&(5,50),(23,529)\\
43&5,29,1123&(5,0),(29,19343)\\
44&5,7,19&(5,50),(7,147)\\
45&5,7,13,1103&(5,75),(7,245),(13,0),(1103,1216609)\\
46&7,23,41&(7,294),(23,8993)
\end{array}
\]
Here is a complete recurrence for verifying the finite calculation.
Work modulo $p^3$, initialize $s=h=1$, $c'=0$, and use $\kappa=6,8$
for $d=3,4$ respectively. For $k=1,\ldots,p-1$, in order, set
\[
 c'\gets c'+h/k,\quad
 h\gets h\,\frac{\kappa(2k-1)(dk-d+1)(dk-1)}{zk^3},
 \quad s\gets s+h.
\]
All denominators are units. By \eqref{ratio} the final $s,c'$ are
$S,C^-$ and the displayed residue is $s(c'-p^2)\bmod p^3$.
For example row 42 at $5$ gives the residue $50$,
as $568/39\equiv2\bmod5$. For the largest case, row 45 at $1103$,
$-77862889/87\equiv1\bmod1103$ and the recurrence gives
$1216609=1103^2$. The script described below checks each table entry
by both this recurrence and the original sums. This proves
Theorem~\ref{Cth}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{Dth}]
The proof of Theorem~\ref{Cth} gives
$S\equiv0\bmod p^2$ and $(1-\lambda)K\equiv0\bmod p$ in the unit case.
For the thirteen exceptional pairs the same two residues vanish.
In detail, the recurrence above gives $s\bmod p^2=0$ in each pair.
For the second test, add $kh$ to a running sum after each update
of $h$. In table order its residues modulo $p$ are
\[
 (4),\quad(4,0),\quad(4,13),\quad(4,6),\quad(4,6,1,0),
 \quad(6,22).
\]
For example, in the last case $z\equiv256\bmod23$, the nonzero
terms of $h_k$ are $1,8,4,9,3,21$ in order, and
$K\equiv8+8+27+12+105=160\equiv22\bmod23$.
The nonzero entries in the displayed list all have $\lambda\equiv1\bmod p$. Now multiply
\eqref{telT} and \eqref{telC} by $S$. Terms with $S^2$,
$S(1-\lambda)K$ or $pSh_p$ vanish modulo $p^3$. The terms left
are precisely $2\sigma\lambda SC$ and $(2+1/\sigma)SC$.
\end{proof}

\section{Scope and reproducibility}
The product for inert primes gives no independent evaluation of $C$
there. For example when $p\mid B$ the congruence for $SC$ alone
cannot tell whether an extra factor of $p$ comes from $S$ or from $C$.
The ordinary division in Section~\ref{sec:rec} would lose precision
in this situation. The statements likewise make no prediction for a
prime dividing a displayed base.

\subsection{Code and reproducibility}
The reproducibility archive, including the source code, test vectors and reference outputs, is deposited at Zenodo: \href{https://doi.org/10.5281/zenodo.25756211}{doi:10.5281/zenodo.25756211}.

The accompanying file \texttt{moments.py} uses only the Python standard
library. Run \texttt{python moments.py} with assertions enabled.
It computes the rational coefficient tables, factors the exception
sets, and checks all thirteen products twice. The second method forms
integer binomial coefficients and cancels rational denominators before
reduction. Using Python 3.12.16 on a CPU, the same program checked all
262 admissible unramified prime--row pairs through $211$ (135 inert,
74 split in the second genus and 53 principal) and the second genus in
row 43 at $1123$. The output is in \texttt{checks.txt}. Only the finite
exception table and the two additional residues for those pairs enter the proofs. The remaining tests provide checks
on signs, precision and normalization. An independent CUDA recurrence
and the integer sums in \texttt{compare.py} produced matching vectors.
The file \texttt{aims\_check.py} checks these vectors against the
formulas for 1,156 unramified prime--row pairs through $1200$.

\subsection{Provenance statement}
The preparation of this manuscript used OpenAI ChatGPT and Codex for
mathematical derivations, literature comparisons, drafting, code and
computational checks. The calculations are elementary exact arithmetic.
No formal verification or completed independent human review is claimed.


\begin{thebibliography}{99}
\bibitem{AIMS} Z.-H. Sun, \emph{Supercongruences involving Ap\'ery-like numbers and binomial coefficients},
AIMS Math. \textbf{7} (2022), 2729--2781.
\href{https://doi.org/10.3934/math.2022153}{doi:10.3934/math.2022153}.
\bibitem{SY} Z.-H. Sun and D. Ye, \emph{Supercongruences involving products of three binomial coefficients via Beukers' method},
Results Math. \textbf{80} (2025), Article 143.
\href{https://doi.org/10.1007/s00025-025-02451-0}{doi:10.1007/s00025-025-02451-0}.
Numbering from \href{https://arxiv.org/abs/2408.09776v4}{arXiv:2408.09776v4}.
\bibitem{SunII} Z.-H. Sun, \emph{Congruences involving the products of three binomial coefficients II},
\href{https://arxiv.org/abs/2611.16834v2}{arXiv:2611.16834v2} (2026).
\bibitem{periods} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,
\emph{Reciprocal moments and third digits of binomial periods at CM parameters},
\href{https://hexagonmath.org/2612.10914v1}{HexagonMath 2612.10914v1} (2026), Section 3.
\bibitem{SunW} Z.-H. Sun, \emph{Ramanujan-type supercongruences involving $\binom{2k}k^2\binom{4k}{2k}$}, \href{https://hexagonmath.org/2612.10579v1}{Hexagon 2612.10579v1} (2026).
\bibitem{prefix} V. Men{\dj}u\v{s}i\'c and S. Pineda Montoya, \emph{Integral difference quotients and cubic Fricke supercongruences}, \href{https://arxiv.org/abs/2612.30971v1}{arXiv:2612.30971v1} (2026).
\bibitem{Bkr} F. Beukers, \emph{Supercongruences using modular forms},
Algebra Number Theory \textbf{20} (2026), 1727--1768. \href{https://doi.org/10.2140/ant.2026.20.1727}{doi:10.2140/ant.2026.20.1727}. Numbering from
\href{https://arxiv.org/abs/2403.03301v3}{arXiv:2403.03301v3}.
\bibitem{CC} H. H. Chan and S. Cooper, \emph{Rational analogues of Ramanujan's series for $1/\pi$},
Math. Proc. Cambridge Philos. Soc. \textbf{153} (2012), 361--383.
\href{https://doi.org/10.1017/S0305004112000254}{doi:10.1017/S0305004112000254}.
\bibitem{CD} S. Chisholm, A. Deines, L. Long, G. Nebe and H. Swisher,
\emph{$p$-adic analogues of Ramanujan type formulas for $1/\pi$},
Mathematics \textbf{1} (2013), 9--30.
\href{https://doi.org/10.3390/math1010009}{doi:10.3390/math1010009}.
\bibitem{Deuring} A. Zaytsev, \emph{Generalization of Deuring reduction theorem},
\href{https://arxiv.org/abs/1209.5207}{arXiv:1209.5207} (2012).
\end{thebibliography}
\end{document}